\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Lie}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\pa}{\partial}
\newcommand{\eps}{\varepsilon}

\newcommand{\HH}{\mathcal H}

\newcommand{\FF}{\mathcal F}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathcal V}
\newcommand{\J}{\mathcal J}
\newcommand{\PP}{\mathcal P}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ein}{\mathsf G}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Finite Matter Tests and the Reconstruction of Nonlinear Einstein Dynamics},pdfsubject={Local identification of a variational metric equation},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Finite Matter Tests and the Reconstruction\\[.15em] of Nonlinear Einstein Dynamics}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How much local data determine the field equation of a measured metric? We study smooth variational equations of order at most two near flat spacetime in four dimensions, with no explicit coordinate dependence. After one scalar calibration, the vanishing of displacement work through degree $m\geq2$ in the metric perturbation determines the Einstein equation through degree $m$ and the bulk action through degree $m+1$. For exact identification from finitely many smooth families on compact windows, the minimum maximal parameter dimension is $50-d$ if the work density is read on a $d$-dimensional affine patch. We attain this bound on local analytic solutions with twelve separately conserved dust streams of positive density away from the vacuum. At one fixed site a single fifty-parameter family suffices. Direct comparison of pointwise stress and metric two-jets on such solutions has the same sharp threshold. At any finite order a single varying amplitude suffices in a region, with tests through order $2m$ for a quadratic start. For linear plane modes the minimum number of covector directions spanning metric three-jets modulo displacements is ten. At ten directions the minimum number of transport velocities is fifteen. With unrestricted directions it is twelve.
\end{abstract}


\section{Introduction}\label{sec:intro}

Suppose matter already measures a common Lorentzian metric and a weak source has fixed the strength of its gravitational response. A term of fourth degree in the metric perturbation can still change the cubic field equation without changing the linear response. Which additional observations rule out such a term? More generally, can a restricted set of fields determine an equation on \emph{all} nearby local data?

Our observation is the first variation of a geometric action under a metric displacement. This work can be measured for each compact vector field or inferred to vanish from a verified local balance with a conserved stress. The second route raises a preparation problem. At zero stress a two-sided differentiable family satisfying the weak energy inequality has vanishing first stress variation. We realize the tests by letting twelve separately conserved densities start at quadratic order.

Our first step separates the consequences of a local differential identity from the observations that imply it. In a fixed chart let $E$ be the metric Euler expression, normalized as in \eqref{eq:variation}. Write $d_g=\sqrt{|\det g|}$ and $\Ein^{ij}(g)$ for the Einstein tensor with both indices raised. We seek to identify
\begin{equation}\label{eq:target}
                 E^{ij}(g)=\chi^{-1}d_g\Ein^{ij}(g)
\end{equation}
near the flat jet. We make no initial assumption that $E$ transforms as a tensor density. Once work vanishes identically, local covariance follows by integrating compact flows. The remaining rigidity is the four-dimensional Lovelock argument. Finite Taylor data require a separate proof since they do not supply a finite symmetry of the action.

\subsection{Three different sampling questions}

The following counts refer to different resources. A parameter is a real variable that changes a whole prepared field. Selecting a point of observation or pairing the work with a vector field does not vary the preparation.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.46\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}r@{}}
\toprule
Information required & Resource counted & Minimum\\
\midrule
Quadratic jet modulo displacements & Directions and velocities & $(5,10)$\\[3pt]
Three-jet modulo displacements & Directions, then velocities & $(10,15)$\\[3pt]
Three-jet with unrestricted directions & Distinct velocities & $12$\\[3pt]
Finite Taylor order in a region & Family dimension & $1$\\[3pt]
Exact smooth law on a $d$-dimensional observation patch & Maximal family dimension & $50-d$\\
\bottomrule
\end{tabular}
\end{center}

The first three rows concern a single point and use both phases and signed rank-one transport sources. The second row minimizes directions first. The last two rows allow designed smooth profiles and count all independent parameters, including changes of representative. Exact work means an identity on a parameter neighborhood. Even knowing every Taylor coefficient need not give that identity. The constructions minimize parameter dimension without limiting the complexity of a profile or the number of readings.

Theorem~\ref{thm:rigidity} identifies the law from a work identity. Theorem~\ref{thm:vel} relates the span of plane modes to a rank test on stress derivatives. Theorems~\ref{thm:one} and \ref{thm:exact} give the finite and exact parameter counts. Theorems~\ref{thm:dust} and \ref{thm:site} construct positive-density solutions attaining them. Corollary~\ref{cor:balanceonly} gives a pointwise alternative using the stress and the metric through second derivatives. The construction starts within the Einstein model to demonstrate attainability. The uniqueness argument allows competitors with no assumed covariance.

\subsection{Relation to previous work}

Lovelock classified divergence-free natural metric tensors of second order \cite{Lovelock,NN}. Anderson and Pohjanpelto studied variationality for natural divergence-free metric equations \cite{AP}. We assume variationality from the outset. At the first undetermined homogeneous order the discrepancy has the abelian gauge symmetry of special gravity. The pair symmetries used below are closely related to Property S in the treatment by Bai and Xing \cite{BX}. The linear Lorentz symmetry needed here follows from the quadratic work test. Consistent spin-two deformations and general covariance have a substantial independent literature \cite{Wald,BDGH}. Our data include a specified nonlinear displacement of the metric.

Inverse problems for the Einstein--scalar field equations can use controlled sources to recover a spacetime when the underlying field equations are prescribed \cite{KLOU}. Here the unknown is the local equation itself. We assume access to local metric data and work, or to the stronger balance and conservation data of Section~\ref{sec:prep}. The observations are local.

There are three further distinctions. The gravitational compass problem \cite{PO} reconstructs a given curvature from relative motion. We count source directions generating a space of possible curvature data. Linearization stability for active Einstein--scalar measurements \cite{KLU} concerns lifting compatible infinitesimal sources. Here the matter model, vacuum and order of onset are different. Finally, local evolution of Einstein--dust data is classical \cite{CBF}. We specify how to solve the constraints while retaining designated metric jets and strict positivity for nonzero parameter.

The starting point is the second edition of \cite{RD}, Volume~14, S10, Propositions P684--P687 and P716--P717. It contains the $80+270$ construction, the cubic and exact work arguments, the ten-direction bound and the conditional solution test. We give a self-contained treatment, extend the order and calibration statements, minimize the number of shared velocities at ten directions and develop the regional identification results. The polynomial structure used for smooth recovery is classical in the inverse calculus of variations \cite{Grigore}. Its use here is to determine how many independent parameters must be varied.

\section{What the displacement identity determines}\label{sec:rigidity}

\subsection{The local class and the test}

Use coordinates $x^0,\ldots,x^3$, $\eta=\diag(-1,1,1,1)$ and $R^\rho{}_{\sigma\mu\nu}=\pa_\mu\Gamma^\rho_{\nu\sigma}-\pa_\nu\Gamma^\rho_{\mu\sigma}+\Gamma^\rho_{\mu\lambda}\Gamma^\lambda_{\nu\sigma}-\Gamma^\rho_{\nu\lambda}\Gamma^\lambda_{\mu\sigma}$. All statements concern an open neighborhood of the flat jet, which we may shrink. Set $h=g-\eta$ and write
\[
       y=(h,\pa h),\qquad H=\pa^2 h,\qquad U=\pa^3 h .
\]
The dimensions of these spaces are respectively $50,100,200$. Write $j^k h$ for the derivatives of all orders through $k$, including the value. Our hypotheses are as follows.
\begin{enumerate}
\item A local action has first variation, for every compactly supported symmetric $k$,
\begin{equation}\label{eq:variation}
     \delta S_g[k]=-\tfrac12\int E^{ij}(y,H)k_{ij}\,\dd^4x .
\end{equation}
Here $E^{ij}=E^{ji}$ is smooth, has no explicit $x$ dependence, has no other fields as arguments and satisfies $E(0,0)=0$. The order bound concerns the Euler equation. We allow nonlinear dependence on $H$.
\item The metric is measured in these coordinates. Displacements act by $\delta_X g=\Lie_Xg$ with $X$ compactly supported. The data in a region are
\begin{align}
 W(g;X)&=\delta S_g[\Lie_X g]=\int X^\nu\B_\nu(E)\,\dd^4x ,\label{eq:work}\\
 \B_\nu(E)&=D_i(E^{ia}g_{a\nu})-\tfrac12 E^{ia}\pa_\nu g_{ia} ,\label{eq:B}
\end{align}
where $D_i$ differentiates a local expression along the field. The sign follows by integration by parts. We call $\B$ the work density.
\end{enumerate}

We sum over full symmetric arrays. In independent field coordinates $A=(i,j)$ with $i\leq j$, the corresponding dual coefficients are $\E^A=(2-\delta_{ij})E^{ij}$. Equality of mixed variations says that $E'_g$ is formally self-adjoint for the full pairing, equivalently that $\E'_g$ is formally self-adjoint in the ten independent coordinates. The same holds coefficient by coefficient on scaling $h$.

Let $D=E'_\eta$ and let $G_1$ be the linearization of $d_g\Ein^{ij}$ at $\eta$. A scalar calibration consists of a specified two-jet $b$ and a linear functional $\ell$ on symmetric outputs such that
\begin{equation}\label{eq:scale}
       \ell(G_1 b)\ne0,\qquad
       \ell(D b)=\chi^{-1}\ell(G_1 b),\quad \chi\ne0 .
\end{equation}
This is one reading of the linear response. The sign and scale of the coupling come from this reading.

\begin{theorem}[Local identification]\label{thm:rigidity}
Assume \eqref{eq:variation} and \eqref{eq:scale}. If all Taylor coefficients of $\B(E)$ at $j^3h=0$ of degrees at most $m$, $m\geq2$, vanish, then
\begin{equation}\label{eq:finite}
  E^{ij}(g)=\chi^{-1} d_g\Ein^{ij}(g)+O(\|j^2 h\|^{m+1}).
\end{equation}
For compact perturbations the action relative to its flat value agrees through degree $m+1$ with the Einstein--Hilbert action
\[
                  S_{\rm EH}(g)=\frac1{2\chi}\int d_g R(g)\,\dd^4x .
\]
If $\B(E)$ vanishes on an open neighborhood of the flat three-jet, \eqref{eq:target} holds on a neighborhood of the flat two-jet. The relative actions agree exactly for compact perturbations whose straight paths stay in the neighborhood.
\end{theorem}

\subsection{Recovering the linear tensor}

\begin{lemma}\label{lem:linear}
Vanishing of the degree-one and degree-two work coefficients implies $D=cG_1$ for a constant $c$.
\end{lemma}
\begin{proof}
The first coefficient gives $\pa_i(Dh)^{ij}=0$. By formal self-adjointness, $D(\Lie_X\eta)=0$ for every $X$. At a point the first and second derivatives of $X$ prescribe the value and first derivative of $\Lie_X\eta$ arbitrarily. Indeed, with $k=\Lie_X\eta$,
\begin{equation}\label{eq:killing}
     2\pa_i\pa_j X_a=\pa_i k_{ja}+\pa_j k_{ia}-\pa_a k_{ij}.
\end{equation}
These jets can be realized by a quadratic vector field. Hence $D$ is homogeneous of differential order two, with constant coefficients.

Take a Lorentz generator $X$ and cut it off outside a neighborhood of the support of a compact $h$. The second work coefficient gives
\[
                     \int (Dh)^{ij}(\Lie_X h)_{ij}\,\dd^4x=0 .
\]
The quadratic coefficient of $E$ pairs with $\Lie_X\eta$, which vanishes wherever that coefficient is supported. Polarization and self-adjointness show that the bilinear form $\int (Dh)^{ij}k_{ij}$ is invariant under the infinitesimal Lorentz action on both arguments. Integrating the generators, $D$ intertwines the connected Lorentz group with the dual action on its output.

For a timelike covector $q$, put $s=\eta^{-1}(q,q)$ and $P=\eta^{-1}-q^\sharp q^{\sharp\,t}/s$. The symbol kills $q\otimes b+b\otimes q$ and is transverse in its output. In the rest frame the trace and traceless symmetric matrices are inequivalent irreducible real rotation modules, with scalar commutants. Homogeneity and Lorentz invariance therefore give the Fourier symbol
\[
                  s\{aP k P+bP\tr(Pk)\}.
\]
The same constants work on both timelike cones by evenness. The only possible nonpolynomial term is $(a+b)q^{\sharp\,i}q^{\sharp\,j}k(q^\sharp,q^\sharp)/s$. Multiplying by $s$ and evaluating the polynomial identity at a nonzero null covector gives $a+b=0$. With Fourier convention $\pa\mapsto\ii q$, the linear Einstein symbol is the displayed expression with $a=-b=1/2$. Equality on an open cone proves the polynomial identity everywhere.
\end{proof}

\paragraph{Why first-order work alone is insufficient.}
Replace the flat background in the linear Einstein density by the constant matrix $\bar g=\diag(-1,2,1,1)$ and call the resulting operator $\bar D$. It is self-adjoint and has identically divergence-free output. It is independent of $G_1$ since at $q=\dd x^0$ the relative weights of the $12$ and $23$ shear polarizations change. Thus
\[
  D_*=\chi^{-1}G_1+\bar D-\frac{\ell(\bar D b)}{\ell(G_1 b)}G_1
\]
passes \eqref{eq:scale} and first-order work. The quadratic action $-\frac14\int h_{ij}(D_*h)^{ij}\,\dd^4x$ realizes this alternative linear law.

\subsection{An algebraic fact about symmetric pairs}

\begin{lemma}[Pair symmetries]\label{lem:pair}
Suppose an array is symmetric within each of $p$ index pairs, with indices taking $n$ values. On the edges of a connected graph on the pairs suppose it satisfies, with other slots fixed,
\begin{equation}\label{eq:pair}
                   T_{ab,cd}+T_{ac,bd}+T_{ad,bc}=0 .
\end{equation}
Then it is symmetric under all pair permutations, \eqref{eq:pair} holds between every two pairs and it vanishes if $p>n$.
\end{lemma}
\begin{proof}
Denote the three terms by $x,y,z$ and their pair reversals by $x',y',z'$. Permuting the indices gives
\[
     x+y+z=x+y'+z'=x'+y+z'=x'+y'+z=0 .
\]
Thus the primed and unprimed triples agree. Edge transpositions generate all permutations, so all cyclic identities follow. An entry with pairs $(ba),(aa)$ is zero by \eqref{eq:pair}. If three copies of $a$ are in three separate pairs, applying \eqref{eq:pair} to $(ab),(ac)$ gives twice the entry plus a term with an $(aa)$ pair, which is zero. Any $2p>2n$ slots contain such a repetition.
\end{proof}

\begin{lemma}[Affineness in second derivatives]\label{lem:affine}
Fix the lower jet. Let $A^{ij}(H)$ be symmetric in $i,j$. Suppose its derivative kills
\[
       \delta H_{ab,cd}=Z_{a,bcd}+Z_{b,acd},
       \qquad Z_{a,bcd}=Z_{a,(bcd)}
\]
and the coefficient of $U$ in $D_j A^{ij}$ is zero. If both conditions hold on a ball in $H$, then $A$ is affine in $H$ there.
\end{lemma}
\begin{proof}
Use derivatives with symmetric slots under full summation. The Hessian
\[
                 A^{ij}{}_{,H_{ab,cd}H_{ef,kl}}
\]
has five symmetric pairs. The first hypothesis gives \eqref{eq:pair} between $ab,cd$ and between $ef,kl$, by differentiation in the other slot. The second gives it between $ij,cd$ and between $ij,kl$, since the third derivatives are arbitrary symmetric triples. These edges connect the five pairs. Apply Lemma~\ref{lem:pair} with $n=4$.
\end{proof}

\subsection{Finite and exact rigidity}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
The linear part is fixed by Lemma~\ref{lem:linear} and \eqref{eq:scale}. The Einstein density in \eqref{eq:target} is variational with convention \eqref{eq:variation} and has zero work by the contracted Bianchi identity. Subtract it and call the difference $A$. Suppose its first nonzero homogeneous term up to degree $m$ has degree $r\geq2$. At that degree \eqref{eq:B} reduces to
\[
                         D_j A_r^{ij}=0 .
\]
Indeed, total differentiation preserves field degree, while multiplication by $h$ or $\pa h$ raises it. For every compact $X$,
$\int A_r(h)^{ij}(\Lie_X\eta)_{ij}=0$. Differentiate in $h$ and use formal self-adjointness to get
\begin{equation}\label{eq:abelian}
                     A'_r(h)[\Lie_X\eta]=0 .
\end{equation}
Arbitrary compact jets may be used in this polynomial identity. Linear and quadratic $X$ near the point remove dependence on $h$ and $\pa h$ by \eqref{eq:killing}. Cubic $X$ gives the first hypothesis of Lemma~\ref{lem:affine}. The divergence gives the second. Affineness contradicts homogeneity of degree $r\geq2$ in $H$ alone. This proves \eqref{eq:finite}.

For exact work we need an argument that also detects functions flat at the origin. Let $F_t$ be a small compactly supported isotopy from the identity. As long as the pulled-back fields remain in the jet domain,
\[
             \frac{\dd}{\dd t}S(F_t^*g)=0
\]
by \eqref{eq:work}, since the derivative of the pullback is a Lie derivative. Vary $g$ by arbitrary compact $k$ and change variables in the integral. With $F=F_1$ and $J=DF$ this gives
\begin{equation}\label{eq:covariance}
      E(F^*g)(x)=|\det J(x)|\,J(x)^{-1} E(g)(F(x)) J(x)^{-t}.
\end{equation}
For the jets needed here choose small Taylor polynomials for the metric perturbation and for $F-\Id$ on a fixed ball, with a fixed cutoff. Interpolation of the latter with zero gives an isotopy. All relevant derivatives remain small after shrinking the initial jet ball. A further small compact variation is then allowed.

At a point fixed by $F$, its first derivative can bring $g$ to $\eta$ by a matrix close to the identity. Its second derivatives can set $\pa g=0$ by the transformation of the connection. With these lower jets fixed, a cubic coordinate change with identity derivative and zero second derivative shifts $H$ by the array in Lemma~\ref{lem:affine}. Equation \eqref{eq:covariance} leaves the output unchanged. The coefficient of $U$ in \eqref{eq:B} gives the other hypothesis since $g$ is invertible. Thus $E$ at the normalized lower jet is affine in $H$. Its constant and linear parts there have already been fixed. The Einstein density is also affine there. Transforming back proves \eqref{eq:target}.

Finally along $g_t=\eta+th$ the action difference relative to flat space is obtained by integrating $-\frac12\int A(g_t)^{ij}h_{ij}$ from $0$ to $1$. This adds one power of the perturbation in the finite case and gives equality in the exact case. No choice of boundary density is determined.
\end{proof}

\begin{example}[The order cannot be increased]\label{ex:flat}
Add $\lambda\int h_{00}^{m+2}\,\dd^4x$ to $S_{\rm EH}$ in the chosen chart with $\lambda\ne0$. The extra Euler component is $-2\lambda(m+2)h_{00}^{m+1}$. It passes all work tests through degree $m$ and changes the next equation coefficient. In particular quadratic work misses a quartic action. Replacing the integrand by $\exp(-1/h_{00}^2)$, extended by zero, passes every Taylor test while changing the smooth local law. Both examples belong to the initial class, where covariance is to be inferred.
\end{example}

\section{From measured fields to jet identities}\label{sec:prep}

\subsection{A full-rank design at one point}

Let $\J$ be the three-jet space at a fixed point and $\V$ its subspace of displacements $j^3\Lie_X\eta$. Write $\J_k,\V_k$ for the homogeneous spacetime Taylor blocks of degree $k$. From \eqref{eq:killing}, homogeneous vector fields of degree $k+1$ map injectively for $k\geq1$. For $k=0$ the kernel on linear fields is the six-dimensional Lorentz algebra. Translations have zero image. Thus
\begin{equation}\label{eq:jets}
\begin{array}{c|rrrr|r}
 k&0&1&2&3&\text{total}\\ \hline
 \dim\J_k&10&40&100&200&350\\
 \dim\V_k&10&40&80&140&270\\
 \dim(\J_k/\V_k)&0&0&20&60&80 .
\end{array}
\end{equation}
The quotient records linearized curvature and its first derivative, with their algebraic and differential identities. We will use only the quotient.

\begin{proposition}[Transfer from one point]\label{prop:onepoint}
Let $g(t)$ be smooth with $g(0)=\eta$. Suppose the jets of its tangents at a point span $\J$. Vanishing of $W(g(t);X)$ for all compact $X$ in a neighborhood, through total degree $m\geq2$ in $t$ or exactly near zero, implies the corresponding conclusion of Theorem~\ref{thm:rigidity} with the scalar calibration.
\end{proposition}
\begin{proof}
Localize each coefficient, or the exact work, by the fundamental lemma of the calculus of variations. The map $t\mapsto j^3(g(t)-\eta)$ at the point has a smooth local right inverse by the rank assumption. Compose with that inverse. Equivalently the first nonzero homogeneous term cannot vanish on the image of a surjective linear map.
\end{proof}

For example, choose $80$ compact profiles $k_a$ by completing a basis of $\V$ with cubic metric polynomials near the point. Prescribe signed linear stresses $T_a=\chi^{-1}G_1 k_a$. They are conserved. Add $270$ compact vector fields $X_b$ whose symmetrized gradients span $\V$. The extra tangents are realized by pullbacks of the proposed family with the time-one flow of $\sum b_iX_i$. Until tested, pullbacks here simply specify new fields. A full rank tangent design also works without using finite pullbacks. Through degree $m$ all \emph{mixed} coefficients are required. Testing the coordinate axes separately loses them.

If a retarded linear transfer is used on Minkowski space, the proposed compact $k_a$ and any solution with the same source and vanishing past curvature have identical curvature. Their difference has zero linearized Ricci tensor. The differential Bianchi identity and its contraction give the homogeneous wave equation for each curvature component. Zero past data give zero curvature. On a ball the linearized connection is then a gradient by the Poincar\'e lemma, and symmetry makes it a Hessian by a second application. Subtracting the associated symmetrized gradient leaves a constant metric perturbation, also a displacement. Thus the linear response fixes the required quotient jets.

\subsection{A conditional test on solutions}\label{sec:onshell}

With the convention $\delta S_{\rm m}=\tfrac12\int d_g T^{ij}\delta g_{ij}\,\dd^4x$, direct expansion gives
\begin{equation}\label{eq:stress}
              \B_\nu(d_g T)=d_g g_{a\nu}\nabla^g_i T^{ia}.
\end{equation}
This is an identity for every symmetric $T$.

\begin{corollary}[Balance and conservation]\label{cor:solutions}
Suppose a family used in any of our work tests consists of actual settings and stresses satisfying
\begin{equation}\label{eq:onshell}
               E(g(t))=d_{g(t)}T(t),\qquad
               \nabla^{g(t)}_i T(t)^{ia}=0
\end{equation}
on the measuring region, exactly or through the required total degree as identities of smooth fields. Then it supplies the corresponding zero-work observations. A measured linear source with a nonzero component of $G_1 b$ supplies \eqref{eq:scale} if the linear balance in that component has the indicated normalization.
\end{corollary}
\begin{proof}
Differentiate the first identity in spacetime as in \eqref{eq:B} and apply \eqref{eq:stress}. Field identities allow this differentiation at every tested parameter order. At flat zero stress the first variation of $d_g T$ is the first variation of $T$.
\end{proof}

The assumption includes variations of the source and of the connection. Conservation of a prescribed first-order stress alone gives no higher-order work identity. Conversely, the inference from \eqref{eq:onshell} uses no finite symmetry of the solution family.

\begin{remark}[A restriction at a positive vacuum]\label{rem:positive}
Suppose $T(0)=0$, the parameters vary on a two-sided neighborhood and the weak energy inequality holds throughout. For any strictly $\eta$-timelike covector $\xi$, $T(t)^{ij}\xi_i\xi_j$ has a minimum at zero. Its first derivative vanishes. Since this holds on an open cone, $T'(0)=0$. Thus a differentiable family of positive stresses through such a vacuum cannot furnish the nonzero signed linear sources of the design. Section~\ref{sec:dust} works directly at this vacuum with quadratic density data.
\end{remark}

\section{How many plane directions are needed?}\label{sec:rays}

Fix $0<v_*<1$. A mode has covector $q=(-z,b)$, $b\in\R^3$, and a velocity $v$ with $|v|<v_*$, $b\cdot v=z$. Its source polarization is $u u^t$, where $u=(1,v)^t$. We allow signed amplitudes, both real phases and reuse of a velocity at different directions. Each direction is a projective ray $[q]$, so that rescaling and reversal cost nothing. These modes are spacelike since $s=q^t\eta^{-1}q>0$.

At each $q$, six velocities suffice to span all symmetric $T$ with $Tq=0$. In affine coordinates $(a,c)$ on the velocity plane, $u$ has coordinates $(1,a,c)$ in a basis of $\ker q$. Thus the criterion is invertibility of the matrix with rows
\begin{equation}\label{eq:veronese}
                         (1,a,c,a^2,ac,c^2).
\end{equation}
For instance $(0,0),(\pm1,0),(0,\pm1),(1,1)$ work after a small affine rescaling into the admissible disk. The calibrated linear equation $G_1 k=\chi T$ gives, modulo $q\odot l=q\otimes l+l\otimes q$,
\begin{equation}\label{eq:polar}
           K(q,T)=\frac{2\chi}{s}
              \left(\eta T\eta-\tfrac12\eta\tr(\eta T)\right).
\end{equation}
Substitution in the symbol of Lemma~\ref{lem:linear} verifies this right inverse, so the six classes span the metric polarization quotient. This is a design for tangents using a calibrated transfer. A linear readout with these properties must be checked if used in the solution test.

At the origin a cosine contributes only the quadratic class and a sine only the cubic class. Lower blocks vanish in the quotient. For a vector space $V$ of covectors set
\[
 \FF_k(V)=\{F:V\longrightarrow\Sym^2 V^*
      \text{ homogeneous polynomial of degree }k,\quad F(q)q=0\}.
\]
Here $F(q)$ is a bilinear form on covectors. A functional on $\J_k$ is determined by its values on $K\otimes q^{\otimes k}$, which have the form $F(q):K$. Annihilating $\V_k$ is exactly $F(q)q=0$, since powers $q^{\otimes(k+1)}$ span the corresponding symmetric tensors. Thus $\FF_k$ is dual to the quotient in \eqref{eq:jets}. With full polarizations a set of directions suffices precisely when evaluation of $F$ there is injective. For a partial list one uses the scalar evaluations $F(q):K(q,T)$. In either setting cubic injectivity implies quadratic injectivity by multiplying a quadratic annihilator by a nonzero linear polynomial.

\begin{lemma}\label{lem:dim}
For $\dim V=n$ and $k=2,3$,
\[
       \dim\FF_k(V)=\binom{n+1}{2}\binom{n+k-1}k
                             -n\binom{n+k}{k+1}.
\]
In particular $\dim\FF_3(V)$ is $2,15,60$ for $n=2,3,4$.
\end{lemma}
\begin{proof}
The map $C(q)\mapsto C(q)q$ from symmetric polynomial matrices of degree $k$ onto vector polynomials of degree $k+1$ has a right inverse. With $Dw$ the Jacobian, take
\[
          C=\frac1k\left(Dw+Dw^t-\frac{\operatorname{Hess}(q^t w)}{k+1}\right).
\]
Euler's homogeneous function identity gives $Cq=w$.
\end{proof}

\begin{theorem}[Minimal directions]\label{thm:rays}
With all admissible polarizations, the least number of directions spanning the quadratic quotient is five. For the entire three-jet quotient it is ten. Both bounds hold in every nonempty open patch of admissible directions.
\end{theorem}

\begin{proof}
For four independent covectors choose coordinates making them the axes. A quadratic $F$ vanishing there has only mixed monomials. The coefficient matrix of $q_i q_j$ kills both $e_i,e_j$ by the repeated-index terms of $F(q)q=0$. Its diagonal entries also vanish, by taking row $k$ and the coefficient of $q_iq_jq_k$ for $k$ distinct from $i,j$. Thus $F_{ij}=a_{ij}q_k q_l$ for complementary pairs, with zero diagonal and symmetric $a_{ij}$ having each row sum zero. Opposite edges have equal coefficients and the three values sum to zero. This leaves a two-dimensional kernel. Dependent quadruples cannot do better by openness of full rank. A fifth ray with all four coordinates nonzero kills the kernel.

For cubics each ray takes values in a six-dimensional space of forms annihilating that ray. Thus at least ten are needed. We give a smaller determinant test for sufficiency. In projective coordinates $(1,x)$, $x\in\R^3$, the matrix is
\begin{equation}\label{eq:chart}
   F(1,x)=\begin{pmatrix}x^t C(x)x&-x^t C(x)\\-C(x)x&C(x)\end{pmatrix},
    \quad C=C_0+C_1+C_2+C_3 ,
\end{equation}
where $C_j$ is symmetric homogeneous of degree $j$. The polynomial degree bound is equivalent to $C_3 x=0$ and $x^t C_2 x=0$. Conversely homogenization then gives a cubic in $\FF_3$.

Suppose ten points $x_i$ determine scalar quadratics uniquely and let $I$ interpolate entrywise in degree at most two. Vanishing at the ten points forces $C=C_3-I(C_3)$. The last condition is invertibility of
\begin{equation}\label{eq:small}
   \FF_3(\R^3)\longrightarrow\{\text{ternary quartics}\},\qquad
   C_3\longmapsto x^t[I(C_3)]_2 x ,
\end{equation}
between spaces of dimension fifteen. An explicit choice of $x_i$ in row order is
\begin{equation}\label{eq:ten}
\begin{array}{rrrrr}
 (-1,-1,-2)&(-1,0,-2)&(-1,0,0)&(-1,1,-1)&(0,-1,-2)\\
 (0,-1,-1)&(0,1,0)&(1,0,-1)&(1,1,-2)&(1,1,-1).
\end{array}
\end{equation}
In the basis below the two determinants, for scalar interpolation and \eqref{eq:small}, are $-48$ and $-26\,542\,080$.

For completeness, list monomials by increasing degree and then lexicographically by nondecreasing index tuples. Let $[x]_\times y=x\times y$. Use columns $[x]_\times A(x)[x]_\times^t$ in lexicographic order $(i,j,k)$, $1\leq i\leq j\leq3$, $1\leq k\leq3$. The symmetric matrix $A$ has $A_{ij}=A_{ji}=x_k$ and other entries zero. Omit $i=j=k$. These fifteen matrices are independent. Indeed if the restriction of a linear combination $A(x)$ to $x^\perp$ vanishes, setting $x_i=0$ gives $A_{ii}=0$ there and hence everywhere by the omitted terms. Testing $x_j e_i-x_i e_j$ then kills every off-diagonal entry. To reproduce the second determinant, for each column solve the scalar evaluation system for each entry at \eqref{eq:ten}, retain the quadratic coefficients, contract with $x$ twice and take the fifteen quartic coefficients.

The covectors $(-1,Mx_i)$ for large $M$ are admissible. The common invertible change of coordinates on covector space preserves the interpolation property by congruence. In both degrees maximal rank is witnessed by a nonzero polynomial minor in the covectors, so it is attained in every open patch.
\end{proof}

\section{Sharing velocities between directions}\label{sec:vel}

\begin{theorem}[Minimal transport velocities]\label{thm:vel}
In the signed plane-mode model of Section~\ref{sec:rays}, for the three-jet quotient with exactly ten directions the minimum number of distinct velocities is fifteen. If arbitrarily many directions are allowed the minimum is twelve. For the quadratic quotient five directions and ten velocities attain the two separate minima simultaneously. All the constructions fit inside $|v|<v_*$ for any $v_*>0$ below one.

More generally, allow all directions compatible with a prescribed finite list of velocities whose four-vectors span spacetime. The cubic metric rank modulo displacements is exactly $24$ plus the rank of the differentiated stresses, as specified in \eqref{eq:ranklaw}.
\end{theorem}

\subsection{An incidence obstruction at ten directions}

At ten directions the evaluation map on $\FF_3(\R^4)$ must be an isomorphism onto the ten full targets. Each ray therefore needs six independent polarizations. Choose six, even if more were available. Group the selected incidences by velocity. Each group, called a block, lies in a three-plane $H=\{q:q(u)=0\}$ in covector space.

\begin{lemma}\label{lem:blocks}
Each block contains at most five rays. Two distinct blocks meet in at most two rays. Two blocks of size five meet in exactly two.
\end{lemma}
\begin{proof}
Restrict a polynomial form to a subspace in its argument and in both bilinear slots. Arbitrary target values on rays in that subspace can be extended to full target values, for instance by a projection onto the subspace fixing the rays. Hence evaluation of the restricted forms is onto. For a three-plane the dimension is $15$ and each ray has target dimension three. For a two-plane they are $2$ and one. This gives the first two bounds, as distinct velocities yield distinct hyperplanes.

Suppose two five-blocks in $H,H'$ share at most one selected ray. On the plane $P=H\cap H'$ choose a nonzero cubic form
\[
        F_P(q)(a,b)=L(q)\det(q,a)\det(q,b)
\]
in plane coordinates, with $L$ linear and vanishing on the shared ray if present. Prescribe zero on the first block and on the second prescribe the evaluations of the pullback of $F_P$ by a projection $H'\to P$. These prescriptions admit full target values at all ten rays, since at a shared ray both are zero. Global surjectivity would give a form having these values. But on either three-plane the five evaluations determine the restriction uniquely by dimension. The two restrictions disagree on $P$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:14}
Sixty selected incidences, six at each of ten rays, with the properties of Lemma~\ref{lem:blocks} require at least fifteen blocks.
\end{lemma}
\begin{proof}
Pad by empty blocks to fourteen if necessary. Let $m$ count the five-blocks. Then $60\leq56+m$. If $d_i$ counts the five-blocks on ray $i$, then
\[
       \sum d_i=5m,\qquad \sum d_i^2=5m+4\binom m2 .
\]
Cauchy's inequality gives $m\leq6$. Each five-block has total intersection size $5(6-1)=25$ with the other thirteen, so it meets twelve twice and one once.

Choose four five-blocks $A,B,C,D$. Counting just these four gives $\sum(d_i-2)=0$ and $\sum(d_i-2)^2=4$. Hence two rays have degree three, two have degree one and six have degree two. The triples must differ. If both were $ABC$, the block $D$ would need six distinct intersections among its five rays. Up to renaming, the intersections force the following membership list.
\begin{equation}\label{eq:pattern}
\begin{array}{c|cccccccccc}
 i&0&1&2&3&4&5&6&7&8&9\\ \hline
 &ABC&ABD&AC&AD&BC&BD&CD&CD&A&B
\end{array}
\end{equation}
Write a subset as a string of its digits. To make the small enumeration explicit, for a candidate $T$ retain it if its intersection sizes with the named blocks are all one or two. The deficit is the sum of two minus these sizes.

If $m=4$, all ten other blocks have size four and at least six have zero deficit. From \eqref{eq:pattern} the zero-deficit quartets are
\[
 (0369,0379),\quad (0568,0578),\quad (1269,1279),\quad
 (1468,1478),\quad 2345 .
\]
Each parenthesized pair shares three digits. At most five can occur.

For $m\geq5$ the possible fifth five-blocks with zero deficit are $25689$, $25789$, $34689$, $34789$. Exchanging $6,7$ and interchanging $A,B$ (with their associated labels) allows us to take $E=25689$. Now put $\delta(T)=10-\sum_{S=A}^E |S\cap T|$ for each remaining block, of any size. Their total deficit is five. The quartets with $\delta\leq1$ are
\[
\begin{array}{c|cc}
 \delta=0&\multicolumn{2}{c}{\delta=1}\\ \hline
 0369&0379&3469\\
 0578&0789&4578\\
 1279&1789&2379\\
 1468&1478&3468\\
 2345&2349&3458
\end{array}
\]
Both lists can be obtained by summing the membership columns of \eqref{eq:pattern} over the $\binom{10}4$ quartets or $\binom{10}5$ quintets, adding the indicator of $E$ for the last table. Each right entry shares three digits with the left entry in its row. Thus each row contributes at most two to $\sum(2-\delta(T))$ over selected quartets. Other quartets contribute at most zero.

For $m=5$ at least eight quartets are needed, giving deficit at least $16-10=6$. For $m=6$ equality in Cauchy's inequality gives degree three at every ray among the six five-blocks. Each quartet therefore meets all six twice, so it occurs in the left column. At least six quartets are needed and only five are available. All cases are impossible.
\end{proof}

\subsection{A design attaining fifteen}

Use $q_i=(-1,M x_i)$ from \eqref{eq:ten} with $M>3/v_*$. Take $v=w/(dM)$ from the following rows $(w_1,w_2,w_3,d)$, read left to right.
\begin{equation}\label{eq:fifteen}
\begin{array}{rrr}
 (-1,-1,0,1)&(-1,0,0,1)&(-1,1,-1,1)\\
 (0,0,-1,1)&(0,1,-1,1)&(0,1,0,1)\\
 (1,1,-1,1)&(-1,-2,-2,1)&(-1,1,-2,1)\\
 (-1,2,0,1)&(2,-1,0,1)&(2,1,-2,1)\\
 (0,0,-1,2)&(1,-1,-1,2)&(1,0,-2,3)
\end{array}
\end{equation}
Select $x_i\cdot w=d$. Each ray has six incidences and each velocity four. Delete from $w$ the first coordinate for which $x_i$ is nonzero. Write the remaining entries as $a,c$. The determinants with rows $(d^2,ad,cd,a^2,ac,c^2)$ in the indicated order are
\[
              6,\ -12,\ -72,\ 12,\ -6,\ 108,\ 12,\ -54,\ 36,\ -12.
\]
These rows differ from \eqref{eq:veronese} only by nonzero row and column factors. Theorem~\ref{thm:rays} and Lemmas~\ref{lem:blocks}--\ref{lem:14} prove the first assertion of Theorem~\ref{thm:vel}.

\begin{remark}[Localization of the design]\label{rem:local}
The full design can be placed near any admissible incident pair $q_*(u_*)=0$. In dual bases arrange that each listed covector has nonzero first component and each velocity vector has nonzero last component. Such bases form a dense open set. Apply $\diag(1,t,t,t^2)$ to covectors and its inverse transpose to vectors. Projectively they tend to the first covector and the last vector. A fixed dual change sends this pair to the prescribed pair. Normalize the vectors to time component one. Incidences, polarization spans on each hyperplane and cubic interpolation are invariant under these changes. The metric transfer \eqref{eq:polar} is evaluated afresh at the resulting spacelike covectors. Small smooth averages of individual modes inside the incidence manifold preserve the finite jet ranks by continuity. Packet averaging can introduce additional velocities and does not preserve a literal discrete count.
\end{remark}

\subsection{When the number of directions is free}

We give integer minors for the remaining assertions. For a covector $q$ and a scaled velocity vector $a=(M,w)^t$ with $q^t a=0$, form
\begin{align}
   K&=2(\eta a)(\eta a)^t-(a^t\eta a)\eta,\qquad
   Q_{ij}=q_i e_j^t-q_j e_i^t\quad(i<j),\label{eq:curl}\\
   Y&=\operatorname{up}(QKQ^t),\qquad Z=q\otimes Y .
\end{align}
Here $Q$ has six rows, and $\operatorname{up}$ lists the upper triangle including the diagonal. Use lexicographic order throughout, derivative index first in tensor products. The scalar factor omitted from \eqref{eq:polar} is nonzero. The arrays $Y,Z$ are linear images of the homogeneous quadratic and cubic jets that vanish on displacements. Indeed the double curl annihilates a symmetrized gradient by commutation of derivatives, and on pure powers it is exactly the displayed contraction. Thus ranks $20,60$ suffice. For stress use $S=\operatorname{up}(aa^t)$ and $q\otimes S$.

On the quadratic quotient the linear Einstein map has image of dimension ten. On the cubic quotient its first derivative has image of dimension at most $40-4=36$ by the four independent divergence equations. The minors below also prove the matching lower bounds on these image dimensions. A fixed velocity supplies at most one stress direction and at most three differentiated stress directions, since $q$ belongs to a three-plane. Consequently the respective lower bounds on velocities are ten and twelve.

\paragraph{Twelve velocities.}
Use $v=w/M$ with the following ordered triples $w$.
\begin{equation}\label{eq:twelve}
\begin{array}{rrrr}
 (-1,-1,-1)&(-1,-1,0)&(-1,0,0)&(-1,0,1)\\
 (-1,1,-1)&(0,-1,-1)&(0,-1,0)&(0,0,0)\\
 (0,1,0)&(1,-1,1)&(1,0,0)&(1,1,-1).
\end{array}
\end{equation}
Use $q=(-w\cdot b,M b)$ for $b=(1,i,j)$, $i,j\geq0$, $i+j\leq3$ integers in lexicographic order, within each velocity. For the differentiated stress minor use instead $b=e_1,e_2,e_3$ within each velocity. With one-based inclusive ranges, set
\begin{align*}
 I&=\{1,\ldots,12,14,\ldots,21\},\\
 L&=I\cup(21+I)\cup\{49,\ldots,54,56,\ldots,63,75,77,78,82,83,84\},\\
 J&=\{1,\ldots,33,35,36,41,42,43,45\}
       \cup\bigcup_{k=5}^{11}(10k+\{1,2,5\}).
\end{align*}
For $M=2$ the determinant of the $Z$ columns on rows $L$, columns $J$, is $28$ modulo $1009$. For $q\otimes S$ use rows $1,\ldots,33,35,36,38$ and all $36$ columns. The determinant is $866$ modulo $1009$. Each stress column is realized up to scale by the Einstein symbol on the corresponding polarization. The cubic rank gives the quadratic rank by the annihilator argument. This proves the twelve-velocity assertion.

\paragraph{Five directions and ten velocities.}
Use $q_i=(-1,M x_i)$ with
\[
        x_i=(1,0,0),\ (0,1,0),\ (0,0,1),\ (1,1,0),\ (1,1,1)
\]
respectively. In lexicographic order of pairs $i<j$ take
\[
\begin{array}{rrrrr}
 (1,1,-1)&(1,1,1)&(1,0,1)&(1,-1,1)&(-1,1,1)\\
 (0,1,-1)&(0,1,0)&(0,1,1)&(0,0,1)&(1,0,0)
\end{array}
\]
as $w$, with $v=w/M$ on the two indicated rays in order $i,j$. At $M=2$ the twenty $Y$ columns on rows $I$ have determinant $592$ modulo $1009$, and the ten stress columns $S$ have determinant $512$. These certificates prove both the image dimension and attainability.

All these minors are polynomials in $M$ with integer coefficients. A nonzero residue at $M=2$ proves nonvanishing for all sufficiently large $M$, allowing arbitrarily small velocity bounds. This proves the numerical bounds in Theorem~\ref{thm:vel}. None of these rank tests bounds the conditioning as $v_*$ decreases.

\subsection{A criterion for any prescribed set of velocities}\label{sec:bank}

Here we prove the rank assertion of Theorem~\ref{thm:vel}. The argument explains why the differentiated stresses alone decide whether all sixty cubic directions are accessible. Let $V$ be the real spacetime vector space, $u_\alpha=(1,v_\alpha)$, and put
\begin{equation}\label{eq:stressspace}
 \mathcal D=\ker\!\left(V^*\otimes\Sym^2 V\longrightarrow V\right),
 \quad
 \mathcal S_{\!u}=\sum_\alpha u_\alpha^\circ\otimes\R u_\alpha^{\otimes 2}
                 \subset\mathcal D ,
\end{equation}
where the map contracts the covector with one vector slot and
$u^\circ=\{q:q(u)=0\}$. Let $\mathcal M_u$ denote the span in $\J_3/\V_3$
of the corresponding cubic metric modes with all nonzero incident $q$.
The differentiated linear Einstein map $L$ is onto $\mathcal D$ by the stress minor above. There is also an intrinsic proof. Its image contains $q\otimes u^2$ for every timelike $u$ and $q(u)=0$, by \eqref{eq:polar}. A functional annihilating these tensors has the form $q(R(u))$ on pure tensors, with $R$ a quadratic vector polynomial parallel to $u$ on the timelike cone. Thus $u_iR_j=u_jR_i$ identically in vector coordinates. Coprimality of distinct coordinates gives $R_i=u_i\lambda$ for a common linear form $\lambda$. These are precisely the four functionals dual to contraction. Thus $\dim\ker L=60-36=24$ and
$L(\mathcal M_u)=\mathcal S_{\!u}$. We prove
\begin{equation}\label{eq:ranklaw}
         \dim\mathcal M_u=24+\dim\mathcal S_{\!u}
              \qquad\text{if }\Span\{u_\alpha\}=V .
\end{equation}
The key is to show that the metric modes already contain $\ker L$.

\paragraph{Complex null polarizations.}
In the notation of Section~\ref{sec:rays} the dual quotient is now $\FF_3(V^*)$, since $V$ here denotes spacetime vectors. Use the flat pairing to identify vectors with covectors and complexify. In the following algebra $q$ denotes the raised covector. The complexified Lorentz quadratic form can be written as a nonzero scalar times the determinant of a $2\times2$ matrix. For example use diagonal entries $q^0\pm q^3$ and off-diagonal entries $q^1\pm\ii q^2$. Write the matrix space as $A\otimes B$ with $\dim A=\dim B=2$. A nonzero null vector has the form $q=a\otimes b$. For $l=a\otimes c$ or $l=e\otimes b$, $q$ and $l$ are null and mutually orthogonal. Hence $l^{\otimes2}$, with indices lowered as needed, has zero linearized Einstein symbol at $q$ by the polynomial symbol in Lemma~\ref{lem:linear}.

These cubic jets span the complexified kernel of $L$. Indeed their double curls, with the extra derivative, are $q\otimes(q\wedge l)^{\otimes2}$. Under
\[
 \Lambda^2(A\otimes B)=
   (\Sym^2 A\otimes\Lambda^2 B)\oplus(\Lambda^2 A\otimes\Sym^2 B)
\]
the first choice gives $q\wedge l=a^2\otimes(b\wedge c)$ in the first summand, up to a fixed normalization. After fixing volume forms, the resulting tensors span a copy of $\Sym^5 A\otimes B$, of dimension twelve. Indeed the pure powers $a^5\otimes b$ span it and $b\wedge c$ can be chosen freely for $b\ne0$. The second choice gives twelve more dimensions in the other exterior summand. The double curl factors through the quotient, so the kernel dimension proves the assertion. This is the two-spinor description of the two curvature polarizations in elementary matrix form, related to the vacuum jet description in \cite{Torre}.

\paragraph{From spacelike readings to null directions.}
Let $F$ be a cubic functional annihilating $\mathcal M_u$, written as a symmetric bilinear form with $F(q)(q,\cdot)=0$. Set
\[
          M(q)=2F(q)-\tr_\eta F(q)\,\eta .
\]
By \eqref{eq:polar}, $M(q)(u_i,u_i)=0$ on $q\perp u_i$.
The denominator in that formula was cleared on the real spacelike hyperplane. Polynomial continuation gives this identity on the complex hyperplane, including its null cone.

Choose four independent $u_i$. For a null $q$ perpendicular to $u_i,u_j$, $i\ne j$, the form $M(q)$ descends on $q^\perp$ to a trace-free form on the nondegenerate two-dimensional quotient $q^\perp/\C q$. Indeed the trace of $F$ there is its full trace, as seen in a null frame containing $q$. The images of $u_i,u_j$ have nonsingular Gram matrix and nonzero mutual pairing, since they are independent real timelike vectors. In this basis both diagonal entries of $M$ vanish. Its trace condition then makes its off-diagonal entry zero. Thus $F(q)(l,l)=0$ for both types of null polarization above at every such intersection.

\paragraph{Extending the intersection data.}
For $q=a\otimes b$ write
\[
 F(a\otimes b)(a\otimes c,a\otimes c)
                    =\det(b,c)^2 P(a,b).
\]
For fixed $a,b$ the binary quadratic in $c$ has $b$ in its radical, which gives the factorization. It is polynomial since the three coefficients of $\det(b,c)^2$ in $c$ have no common polynomial factor in $b$. The bidegree of $P$ is $(5,1)$. On the projective null quadric the equation $q\perp u_i$ is the graph $[b]=[B_i a]$ of an invertible matrix $B_i$. In coordinates the equation is a bilinear form in $a,b$ obtained by polarizing the determinant against $u_i$. Rotating its coefficient vector in $b$ by a fixed skew matrix gives $B_i a$. This correspondence is linear and invertible in $u_i$, and $\det B_i\ne0$ because $u_i$ is non-null.

Write $d_{ij}(a)=\det(B_i a,B_j a)$. The two-plane perpendicular to two independent timelike vectors is positive definite over the reals. It supplies two distinct complex null lines. Three of the chosen vectors have a spacelike one-dimensional common orthogonal, hence no common null line. Consequently on each graph there are six distinct intersection points. The binary sextic $P_i(a)=P(a,B_i a)$ vanishes there, so
\[
             P_i=\lambda_i\prod_{j\ne i} d_{ij},\qquad 1\leq i\leq4 .
\]
For three indices $i,j,k$ with remaining index $l$, linearity in $b$ gives $d_{jk}P_i+d_{ki}P_j+d_{ij}P_k=0$. Cancelling the common nonzero polynomial $-d_{ij}d_{jk}d_{ki}$ yields
\[
                  \sum_{i=1}^4 \lambda_i d_{il}=0
                         \qquad (l=1,\ldots,4).
\]
For generic $a$, $(\sum_i\lambda_i B_i)a$ is parallel to all $B_l a$, so it is zero. Independence of the four matrices gives all $\lambda_i=0$. Since two of the $B_i a$ already span $B$ for generic $a$, $P$ vanishes. Interchanging $A,B$ proves the same for the second polarization. Hence $F$ annihilates $\ker L$. Duality proves \eqref{eq:ranklaw} over the reals.

\paragraph{A small test at twelve velocities.}
Full differentiated stress rank implies that the $u_i^2$ span $\Sym^2 V$. Indeed $\mathcal D$ contains $q\otimes u^2$ for every $u$ and $q\in u^\circ$. Contracting in its first slot produces all pure squares. For twelve velocities put $S_i=\operatorname{up}(u_i u_i^t)$ and let $S$ have columns $S_i$. When $\rank S=10$, take a basis $\alpha,\beta$ of its kernel. A dependence $\sum q_i\otimes S_i=0$ has the form $q_i=\alpha_i p+\beta_i r$ for two covectors $p,r$. The twelve conditions $q_i(u_i)=0$ give the matrix with rows
\begin{equation}\label{eq:smallstress}
                     (\alpha_i u_i^t,\ \beta_i u_i^t).
\end{equation}
Thus rank ten for $S$ and rank eight in \eqref{eq:smallstress} are necessary and sufficient for cubic spanning. The algebraic stress criterion is invariant under a common invertible change of vector coordinates by \eqref{eq:stressspace}. The plane-mode interpretation requires timelike physical velocities.

For \eqref{eq:twelve}, compute with $u_i=(1,w_i)$ before the common velocity rescaling. The determinant of the first ten columns of $S$ is $-16$. Normalize the last two rows of $(\alpha,\beta)$ to the identity. Rows $1,2,3,4,5,6,7,10$ of \eqref{eq:smallstress} have determinant $-24$. Hence every $M>\sqrt3/v_*$ works. For each velocity the ten choices $b=(1,i,j)$ used above suffice for all incident directions by interpolation of ternary cubics. In the chart with first coordinate one the integer triangle $i+j\leq3$ is unisolvent by the falling factorial basis. The original large minors give an independent check at fixed scales.

\section{One amplitude at every finite order}\label{sec:one}

At a point the full tangent test of Proposition~\ref{prop:onepoint} asks for $350$ independent variables. All points in a region sample the same function $\B$ because it has no explicit coordinate dependence. The polynomial identifiability criterion in \cite{SB} asks whether a nonzero polynomial vanishes on the measured features. Here the features must be the derivatives of a single metric profile. We construct such a profile subject to the plane-mode constraint.

\begin{theorem}[One varying profile]\label{thm:one}
There is a compact smooth profile $k$ such that for every smooth family
\[
                     g(t,x)=\eta+t k(x)+O(t^2)
\]
and every finite $m\geq2$, vanishing of the work coefficients through $m$ for all compact $X$ in a fixed open region implies \eqref{eq:finite} under \eqref{eq:scale}. For each fixed $m$ an elementary upper bound on the number of test fields is
\begin{equation}\label{eq:finitecount}
                       4\binom{349+m}{m}
\end{equation}
where the fields are fixed and compactly supported. Section~\ref{sec:counts} reduces this bound using variationality. On the measuring region $k$ can be taken to be a superposition of modes from the ten-direction design and linear displacements.
\end{theorem}
\begin{proof}
Take $80$ real plane modes giving a basis of the quotient and $270$ displacement modes completing a basis of $\J$ at the origin. The latter can be chosen as symmetrized gradients of sinusoidal vector fields. Indeed plane waves with both phases span vector jets through order four by polynomial duality, and the jet map to $\V$ is linear. Call the resulting metric modes $k_a$. Shift each phase by $-\pi/2$ so that differentiation in its phase at zero restores the original mode. Small rescalings of each frequency retain independence. For displacements one can rescale the vector amplitude inversely.

Choose a line $x=\sigma e$ on which every frequency is nonzero. By the independent small rescalings arrange that $\omega_a=q_a(e)$ have no nontrivial integral relation. This excludes a countable union of proper hyperplanes in the rescaling variables. The sum $k$ of the shifted modes, cut off outside the measuring patch, satisfies on a line segment inside the patch
\[
         j^3 k(\sigma e)=\Phi(\sigma\omega),\qquad
         \Phi:(\R/2\pi\mathbb Z)^{350}\longrightarrow\J .
\]
In $\Phi$ each entry is a sum of single-phase sines and cosines with the appropriate powers of the fixed covectors. Its derivative at zero is invertible by the phase choice.

If a polynomial $P$ vanishes on this jet curve, $P(\Phi(\sigma\omega))$ is a finite sum of exponentials with distinct real frequencies after collecting equal Fourier indices. Vanishing on an interval forces all coefficients to vanish, by the Vandermonde determinant of their derivatives. Thus $P$ vanishes on the image of the whole torus. This image contains an open set by the inverse function theorem. Consequently $P=0$.

Suppose all work density coefficients of degrees below $r$ already vanish as jet polynomials. The degree-$r$ coefficient on the family is then $\B_r(j^3 k(x))$, regardless of the higher derivatives of $g$ in $t$. Localization and the previous paragraph give $\B_r=0$. Starting from $\B(0)=0$, induction and Theorem~\ref{thm:rigidity} prove the claim.

Choose $\binom{349+m}{m}$ points on the segment whose evaluations form a basis of the dual of the homogeneous polynomials of degree $m$ on $\J$. Their evaluations are injective on every lower homogeneous degree as well. Indeed multiply a putative annihilator by a power of any nonzero linear form to reach degree $m$. Replace each point evaluation by integration against a smooth unit-mass bump near that point. Full column rank persists simultaneously for the finitely many degrees by continuity. Use each bump in the four coordinate components of $X$ and repeat the induction. This proves \eqref{eq:finitecount}.
\end{proof}

The one-amplitude minimum here presupposes that every family starts at the flat field. With zero parameters the work there contains no information about a nonlinear correction. The profile in the theorem contains many modes, with their relative amplitudes fixed in advance. The argument uses polynomial uniqueness along a curve. For a real analytic Euler expression, vanishing of every tested Taylor coefficient gives the exact law by convergence of the jet series. Example~\ref{ex:flat} explains why this last inference fails in the smooth class.

\section{Sharp parameter counts for exact smooth recovery}\label{sec:exact}

We now specify the observation model. There are finitely many families $g_\alpha(t,x)$, smooth on neighborhoods of the closures of bounded parameter balls and of a bounded measuring region with compact closure, with $g_\alpha(0,x)=\eta$. We may work inside arbitrarily small such balls. The cost is the largest parameter dimension among the families. Every independent change in a field, including a pullback parameter, counts. Observations consist of the work for all compact $X$ in the region, equivalently $\B$ there. More generally, for $1\leq d\leq4$ let the observation set be a bounded relatively open patch of a $d$-dimensional affine plane. For $d=0$ allow any finite set of sites chosen in the design. On lower-dimensional sets we require the values of $\B$ themselves, for all parameters. We do not infer normal derivatives from tangential measurements. No transverse variations of the law are observed beyond the scalar calibration at flat space. To infer work density from balance on a lower-dimensional patch one needs the balance with its full first spacetime derivatives there. Point values of the balance alone cannot be differentiated in the missing directions.

\begin{theorem}[Sharp smooth thresholds]\label{thm:exact}
Within this model and the class \eqref{eq:variation}, subject to \eqref{eq:scale}, the minimum cost of a test forcing \eqref{eq:target} near flat space is
\[
                         k_{\min}(d)=50-d,\qquad 0\leq d\leq4 .
\]
In particular the minima are $50$ at finitely many fixed sites, $49$ on a straight worldline segment, $47$ on a spatial slice and $46$ in a spacetime region. One family suffices in each upper bound. Its first tangent can have a designed conserved linear source, and every other tangent can be a compact displacement. The upper bounds persist for arbitrary smooth nonlinear extensions with these tangents. Below the stated dimensions there are smooth variational perturbations invisible even in the full equation on the sampled fields.
\end{theorem}

\subsection{Only the lower jet needs an open set}

\begin{lemma}[Polynomial dependence]\label{lem:poly}
Each component of $E$ is a polynomial of degree at most four in $H$ with smooth coefficients in $y$. Each component of $\B$ at fixed $y$ belongs to
\begin{equation}\label{eq:poly}
   \PP=\PP_{\leq5}(H)\ \oplus\
             \bigoplus_{a=1}^{200} U_a\PP_{\leq3}(H),
\end{equation}
where $\PP_{\leq j}$ denotes scalar polynomials of total degree at most $j$.
\end{lemma}
\begin{proof}
We give the needed bound directly from a Helmholtz identity, a special case of the polynomial structure in \cite{Grigore}. Take independent field labels $A,B,C$ and let $p^B_i=\pa_i h^B$. Use the dual variables $\E^A$ from Section~\ref{sec:rigidity} and symmetric differentiation in the derivative indices $i,j$ of $H^B_{ij}$. Comparing the first-order coefficients of $\E'$ and its formal adjoint, using equality of their principal parts, gives
\[
  \E^A_{,p^B_i}+\E^B_{,p^A_i}=2D_j\E^A_{,H^B_{ij}} .
\]
The coefficient of arbitrary third derivatives $U^C_{jkl}$ gives
\[
     \operatorname{Sym}_{jkl}
          \E^A_{,H^B_{ij}H^C_{kl}}=0.
\]
Differentiate three more times in $H$. In the fifth derivative, with all field labels fixed, any two derivative pairs satisfy \eqref{eq:pair}. Indeed the chosen slots can be differentiated first by commutation of mixed derivatives. Lemma~\ref{lem:pair} applies to the derivative indices alone and makes this fifth derivative zero. Taylor expansion along $H$ gives the claimed polynomial. In \eqref{eq:B}, differentiating a coefficient in $p$ can add one power of $H$, and differentiating in $H$ gives a factor of $U$ with at most three powers of $H$.
\end{proof}

\subsection{Reducing the number of readings}\label{sec:counts}

Interpolating all the monomials in \eqref{eq:poly} would use $131\,930\,846$ nodes. We now give smaller bounds, valid for arbitrary smooth extensions of the prescribed tangents. They will also apply to the matter construction in Section~\ref{sec:dust}.

For $0\leq j\leq4$ let $\mathcal W_j$ be the space of homogeneous scalar polynomials of degree $j$ in $H$ whose coefficient arrays satisfy \eqref{eq:pair} between any two Hessian derivative pairs, with field labels held fixed. By the proof of Lemma~\ref{lem:poly}, $E$ and its lower-jet derivatives lie componentwise in $\mathcal W=\bigoplus_{j=0}^4\mathcal W_j$. We have
\begin{equation}\label{eq:dims}
 \dim\mathcal W_j\leq \binom{9+j}{j} a_j,\qquad
             (a_0,a_1,a_2,a_3,a_4)=(1,10,20,10,1).
\end{equation}
Indeed Lemma~\ref{lem:pair} allows permutation of the derivative pairs alone. Commuting the $H$ derivatives then permits separate permutation of the field labels. For two pairs the fully symmetric part is zero by \eqref{eq:pair}, leaving at most $55-35=20$ entries. With three or four pairs every index occurs at most twice. Repeated indices can be brought together using $T_{ab,ac}=-T_{aa,bc}/2$. With three pairs the multiplicity patterns $(2,2,2,0)$ and $(2,2,1,1)$ leave at most $4+6=10$ entries. Four pairs leave only $(2,2,2,2)$. This proves \eqref{eq:dims} and $\dim\mathcal W\leq4116$.

\paragraph{Exact work.}
Use a single scalar interpolation space
\begin{equation}\label{eq:nodes}
 \mathcal P_*=\R+\sum_{c=1}^{100}H_c\mathcal W+
                         \sum_{i=0}^3 L_i\mathcal W,\qquad
 L_i f=\sum_{A,j,k}U^A_{ijk}\frac{\pa f}{\pa H^A_{jk}} .
\end{equation}
The derivative convention is as in Lemma~\ref{lem:poly}. Differentiation in $H_c$ preserves $\mathcal W$ and lowers degree. Euler's identity therefore gives $\mathcal W\subset\R+\sum H_c\mathcal W$. The total derivative in \eqref{eq:B} now gives $\B_\nu\in\mathcal P_*$ at each fixed $y$. In particular the $U$ terms come from just four linear maps. Counting all quadratic monomials in the $100$ Hessian entries only once gives
\begin{equation}\label{eq:N}
 N=\dim\mathcal P_*
 \leq 1+100+5050+100(1100+2200+715)+4(4116-1)
 =423\,111 .
\end{equation}
The space is graded separately in $H$ and $U$. It is also invariant under translations of these arguments. For $H$ this follows by differentiation, and a translation of $U$ in $L_i f$ adds only derivatives of $f$.

Any nonempty open set of $(H,U)$ contains $N$ nodes at which evaluation determines $\mathcal P_*$, since otherwise a nonzero polynomial would vanish on that set. Call these nodes unisolvent. This property is open and survives a common nonzero rescaling of $H$ and of $U$ with possibly different factors. The bound counts nodes for one interpolation, with several such lists allowed in a regional design. If instead the values of two candidate Euler laws are compared directly, their difference at each $y$ belongs to $\mathcal W$ componentwise, so at most $4116$ unisolvent nodes suffice for that comparison.

\paragraph{Finite work.}
The number in \eqref{eq:finitecount} can also be reduced. Define
\[
 D_r=\sum_{j=0}^{\min(4,r)}
 \binom{49+r-j}{r-j}\binom{10+j}{j+1}a_j .
\]
The degree-$r$ homogeneous part of the entire Euler array has dimension at most $D_r$ as it varies over the class. The principal Helmholtz identity
$\E^A_{,H^B_{ij}}=\E^B_{,H^A_{ij}}$
allows interchange of the output label and each of the $j$ field labels. This explains the symmetric count for $j+1$ labels in addition to the lower-jet monomials.

We claim that a single list of at most
\begin{equation}\label{eq:improved}
                       \max\{D_1+D_2,D_m\}
\end{equation}
compact vector fields suffices in Theorem~\ref{thm:one}. The first two work coefficients on jet space belong to linear images of the first Euler coefficient and of the first two Euler coefficients together, respectively. Once those work identities are established, Theorem~\ref{thm:rigidity} identifies the law through degree two. For $r\geq3$ subtract the calibrated Einstein law. Inductively the work at degree $r$ is only the flat divergence of the first possible discrepancy, a space of dimension at most $D_r$. These bounds are nondecreasing for $r\geq3$.

For each of these finite-dimensional spaces of vector-valued polynomials, restriction to the profile separates its elements by Theorem~\ref{thm:one}. Pairing with arbitrary compact vector fields therefore spans its dual. A common list exists by taking linear combinations in the span of the finitely many individual lists. A full-rank minor for each degree is a nonzero polynomial in the combination coefficients, so the finitely many conditions hold simultaneously for some choice. In the induction the lower work coefficients vanish identically before the next one is tested. For $m=3$ this gives $1\,149\,400$ pairings in place of $28\,828\,800$. Both counts are sufficient upper bounds.

\subsection{The lower bounds}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:exact}]
Project each sampled jet onto $y=(h,\pa h)\in\R^{50}$. If the cost is $k$, the union $K$ of lower-jet images of the compact closures is compact. It has measure zero when $k+d<50$, by the dimension bound for smooth maps, including the case of a finite union of sites. Thus the complement contains balls arbitrarily close to zero.

Choose disjoint closed balls of radii $r_n$ and centers $y_n$ in the complement with $|y_n|\downarrow0$ geometrically and $r_n<|y_n|/4$. Take a standard smooth bump $\psi$ supported in the unit ball and equal to one near zero. Write $z$ for the $h_{00}$ coordinate of $y$ and $z_n$ for that of $y_n$. Add to $S_{\rm EH}$ the integral of the density
\begin{equation}\label{eq:invisible}
       f(y)=\sum_n e^{-1/r_n^2}(z-z_n)\psi((y-y_n)/r_n).
\end{equation}
For each derivative order the exponential dominates every inverse power of $r_n$. Thus $f$ extends smoothly and flatly at zero. Every derivative vanishes on $K$. Its Euler contribution has order at most two and vanishes together with its total derivatives on all observed jets. The calibration is unchanged. Yet around each center the density is linear in $z$ with nonzero slope and independent of $p$, giving a nonzero Euler correction. These centers accumulate at the flat jet. This proves both lower bounds.
\end{proof}

\subsection{Trading observation coordinates for controls}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:exact} for $1\leq d\leq4$]
Write $k=50-d$ for the number of parameters. We exploit the $d$ free coordinates of the observation point to complete a map onto the fifty lower entries. The essential issue is to reach the \emph{same} lower jet with enough different upper jets.

\paragraph{Local models for one direction.}
Fix a unit vector $u=(a,p)$ in lower-jet space. At the origin of a model ball prescribe a cubic tangent $k_1$ with
\[
                 (j^1 k_1,\pa^2 k_1,\pa^3 k_1)=(u,H,U).
\]
The four columns of the spatial and temporal derivative of $j^1 k_1$ are
\[
                       C(H)=(p_{\cdot i}, H_{\cdot\,ji})_{i=0}^3 .
\]
We can make these columns independent and keep $u$ outside their span. If $p\ne0$ choose a field label $B$ with $p^B\ne0$ and a different label $A$. Take $H^A$ the $4\times4$ identity and all other Hessians zero. The columns are independent by their $A$ derivative entries and have zero $B$ derivative entries. For $p=0$ any $A$ works since the value part of $u$ is then nonzero.

Restrict $C(H)$ to the observation plane by multiplying on the right by a fixed $4\times d$ basis matrix $B$, and denote the result by $C_d(H)$. The $d$ columns are still independent modulo $u$. Choose a $50\times k$ matrix $P$ with first column $u$ completing these $d$ columns to a basis. Keep $P$ fixed. The condition
\[
                         \det[P\ C_d(H)]\ne0
\]
is open in $(H,U)$, so choose $N$ unisolvent nodes $(H_i,U_i)$ there. On separate copies of the model ball take the corresponding cubic $k_1$ at each center. For $2\leq b\leq k$ take affine tangents $k_b$ with lower jets the remaining columns of $P$. These are locally symmetrized gradients of quadratic vector fields by \eqref{eq:killing}.

\paragraph{Matching the lower jet.}
For a smooth extension with these tangents write $h(t,x)=g(t,x)-\eta$. Use local coordinates $\xi\in\R^d$ about each center $x_i^0$ on the plane and form
\[
              \Psi_i(r,s,\xi)=r^{-1}j^1 h(rs,x_i^0+B\xi),\qquad s\in\R^k.
\]
The formula extends smoothly to $r=0$ by integrating the parameter derivative. There it equals $\sum_b s_b j^1 k_b(x_i^0+B\xi)$. At $(0,e_1,0)$ the value is $u$ and the derivative in $(s,\xi)$ is $[P\ C_d(H_i)]$. The inverse function theorem yields $s_i(r,v),\xi_i(r,v)$ near $(e_1,0)$ such that
\[
                    j^1 h(r s_i(r,v),x_i^0+B\xi_i(r,v))=r v
\]
for $v$ near $u$ and $r$ small. The upper jets divided by $r$ also extend smoothly. At $(0,u)$ they are exactly $(H_i,U_i)$. Shrinking neighborhoods for the finite list keeps the scaled nodes unisolvent. Hence the actual upper jets at the common lower jet $r v$ are unisolvent whenever $r\ne0$.

\paragraph{One family for all directions.}
To choose the patches before specifying a nonlinear extension, first perform the local inversions at $r=0$ on the model polynomials. Choose smaller open spherical caps whose closures lie inside the inversion and unisolvence neighborhoods. Compactness gives a finite cover. Translate the finitely many model balls to disjoint positions with centers on the observation plane. Cut off $k_1$ and the vector fields producing $k_b$ outside the respective inner balls and sum over the copies. This defines one tangent per parameter. If necessary a common dilation fits the configuration inside the measuring region. It transforms lower jets by the same invertible map $(a,p)\mapsto(a,\lambda p)$, so the images of the cones still cover every direction. It rescales $H,U$ by $\lambda^2,\lambda^3$ and preserves unisolvence. Equivalently one can perform the inversion in the original rescaled coordinates. For any smooth nonlinear extension the inversions persist for small $r$ uniformly on the smaller closed caps, by the parameter inverse function theorem and compactness. The allowable radius may depend on the extension.

Thus for every sufficiently small $y\ne0$, zero work supplies zeros of $\B(y,\cdot,\cdot)$ at a unisolvent list. Equation \eqref{eq:nodes} implies its vanishing for all nearby $H,U$. Continuity adds $y=0$, and Theorem~\ref{thm:rigidity} gives the claim. The first tangent has compact conserved linear source $\chi^{-1}G_1 k_1$. The remaining tangents have zero linear source. Unisolvence ensures that the Hessians at the centers cannot all be killed by $G_1$, so a nonzero calibration component is available if the corresponding balance is measured.
\end{proof}

\subsection{Fifty variables at fixed sites}

\begin{proof}[Proof of fixed-site sufficiency in Theorem~\ref{thm:exact}]
Choose $N$ centers and unisolvent nodes $(H_i,U_i)$. At each center give the fifty tangents the standard lower-jet basis and give only the first tangent nonzero upper data, namely $(H_i,U_i)$. Use the same cutoff construction. For each site invert the map from parameters to the lower jet $y$ near zero. The resulting upper jets are
\[
                     (H_i(y),U_i(y))=y_1(H_i,U_i)+O(|y|^2).
\]
Choose a homogeneous basis of $\mathcal P_*$ in \eqref{eq:nodes} and let $D_*$ be the sum of the total degrees of its elements in $(H,U)$. The determinant of the evaluation matrix has leading homogeneous term $c\, y_1^{D_*}$, $c\ne0$, by factoring the lowest degree in each column. Its $D_*$-th derivative in $y_1$ is therefore nonzero on a small ball by continuity. Its zero set has empty interior there. Unisolvence on the dense complement and continuity prove the full identity, even for smooth nonlinear extensions.
\end{proof}

Two limitations of the threshold are worth stressing. The cost counts continuously adjustable parameters. The number of settings at which the field is read can be much larger, even with only one family. Also, compactness and the finiteness of the family list enter the lower bound. Without them a lower-dimensional image can be dense.

\section{Positive matter on local solutions}\label{sec:dust}

We now address the vacuum obstruction in Remark~\ref{rem:positive}. Instead of a signed first variation of density, we use a nonnegative quadratic leading term. The matter model consists of twelve noninteracting pressureless streams, each following timelike geodesics and conserving its own particle current. All velocities specified below are limiting coordinate velocities at the flat field. They evolve in the perturbed metric.

\pagebreak[3]
\begin{theorem}[Local realization with positive densities]\label{thm:dust}
Fix $0<v_*<1$ and the twelve velocities in \eqref{eq:twelve}, with $M>\sqrt3/v_*$. There are local real analytic families of solutions of the Einstein equations with twelve dust streams, flat with zero densities at parameter zero and with all densities strictly positive at every sufficiently small nonzero parameter, having the following properties.
\begin{enumerate}
\item One family with one parameter identifies the equation through every prescribed degree $m\geq2$ by work through degree $2m$ in the parameter and one quadratic calibration. The finite list bound \eqref{eq:improved} applies. The degree $2m$ cannot in general be lowered for a family with zero first metric variation.
\item For each $0\leq d\leq4$, finitely many such families of dimension $50-d$ on a common local window identify the exact smooth equation in the observation model of Theorem~\ref{thm:exact}. The lower bound remains valid even if the full field equations are compared at every observed point.
\end{enumerate}
The identifications are among all smooth candidates \eqref{eq:variation} that pass the indicated tests. Analyticity is used to construct the observed families only.
\end{theorem}

This is an existence and distinguishability statement. We construct data within the Einstein model, then ask which other laws can agree with those data. A candidate need not admit the same initial value formulation. The result gives no prescription for producing a desired family in an arbitrary unknown system.

\subsection{Stress data and an analytic solution lemma}

Write $\tau=x^0$, let spatial indices be $a,b,c$, and set $V_\alpha=(1,v_\alpha)$, $\theta_\alpha=(-g(V_\alpha,V_\alpha))^{1/2}$. The proper density is $\rho_\alpha$, the unit velocity is $V_\alpha/\theta_\alpha$, and $n_\alpha=d_g\rho_\alpha/\theta_\alpha$. A system regular at zero density is
\begin{align}
 T^{ij}&=\sum_\alpha\frac{n_\alpha}{d_g\theta_\alpha}V_\alpha^i V_\alpha^j,
 & \pa_\tau n_\alpha+\pa_a(n_\alpha v_\alpha^a)&=0,\label{eq:dustmass}\\
 (\pa_\tau+v_\alpha^b\pa_b)v_\alpha^a
   &=-\Gamma^a_{ij} V_\alpha^i V_\alpha^j+
            v_\alpha^a\Gamma^0_{ij}V_\alpha^i V_\alpha^j .\label{eq:dustvel}
\end{align}
Here the second line is the geodesic equation parametrized by coordinate time. Together these equations imply covariant conservation of each stress. No equation divides by a density. At zero density we choose the limiting velocity by smooth extension. The reference speeds are strictly below $v_*$, so the same bound holds on a smaller window. We use an analytic local argument, distinct in scope from the smooth isolated-body problem in \cite{CBF}.

Denote the flat constant velocities by $u_\alpha=(1,v_\alpha^0)$, where the superscript on the three-vector $v_\alpha^0$ labels the reference value. Two linear maps control the construction,
\begin{align}
  (c_\alpha)&\longmapsto\sum_\alpha c_\alpha u_\alpha^{\otimes2},
   &\R^{12}&\longrightarrow\Sym^2 V,\label{eq:map0}\\
  (b_\alpha)&\longmapsto\sum_\alpha b_\alpha\otimes u_\alpha^{\otimes2},
   &\bigoplus_\alpha u_\alpha^\circ&\longrightarrow\mathcal D .\label{eq:map1}
\end{align}
The first is onto and the second is an isomorphism by Section~\ref{sec:bank}. Hence every affine symmetric stress with zero flat divergence has a representation
$\sum_\alpha(c_\alpha+b_\alpha(x))u_\alpha^{\otimes2}$
by separately transported affine densities. In particular let
\[
           T_*=\sum_\alpha u_\alpha^{\otimes2},\qquad
                       G_1 k_*=\chi T_* ,
\]
where $k_*$ is a homogeneous quadratic metric polynomial, available by the rank-ten stress calculation. Near the constant stress $T_*$ take a fixed linear right inverse for the change of the constants from $c_\alpha=1$. For sufficiently small affine perturbations every coefficient stays positive on a fixed small ball.

\begin{lemma}[Lifting a leading metric variation]\label{lem:lift}
Let $K(t,x)$ be homogeneous quadratic in a real parameter vector $t$, analytic near the spacetime origin. Suppose
\begin{equation}\label{eq:lift}
 \chi^{-1}G_1 K=\sum_\alpha \lambda_\alpha(t,x)u_\alpha^{\otimes2},
 \quad u_\alpha^i\pa_i\lambda_\alpha=0,\quad
 \lambda_\alpha\geq c|t|^2
\end{equation}
on a neighborhood for some $c>0$, with $\lambda_\alpha$ analytic and homogeneous quadratic in $t$. Then there is a local analytic Einstein--dust family with
\[
        g=\eta+K+O(|t|^4),\qquad
        n_\alpha=\theta_\alpha^{\rm flat}\lambda_\alpha+O(|t|^4),
        \qquad v_\alpha=v_\alpha^0+O(|t|^2).
\]
Here $\theta_\alpha^{\rm flat}=\sqrt{1-|v_\alpha^0|^2}$. The estimates hold with spacetime derivatives on a smaller closed window.
\end{lemma}

\begin{proof}
We give the analytic initial value argument to specify which constraints must be met. Prescribe the lapse and shift of the trial metric $\widehat g=\eta+K$ throughout the patch. At $\tau=0$ take its spatial metric $\gamma$ and $\pa_\tau\gamma$, and set the coordinate velocities to their reference values. Start the densities at $n_\alpha=\theta_\alpha^{\rm flat}\lambda_\alpha$. Write $N_0$ for the future unit normal to the initial slice. The four equations
\[
       (\Ein-\chi T)(N_0,N_0)=0,\qquad
       (\Ein-\chi T)(N_0,\pa_a)=0
\]
use covariant components. Their geometric sides depend only on these metric data and spatial derivatives by the Gauss and Codazzi equations. The matter sides are linear in the densities. At flat space their columns are proportional to $(1,-v_\alpha^0)$, with nonzero factors. Four independent columns exist by \eqref{eq:map0}. Solve for these four densities analytically at each initial point, leaving the other eight unchanged. By \eqref{eq:lift} the residual before correction is $O(|t|^4)$, so the corrections are of that order.

Evolve \eqref{eq:dustmass}--\eqref{eq:dustvel} and the six spatial equations
\begin{equation}\label{eq:spatial}
                 R_{ab}=\chi(T_{ab}-\tfrac12\gamma_{ab}\tr_g T).
\end{equation}
With lapse $N$ and shift prescribed, the coefficient of $\pa_\tau^2\gamma_{ab}$ in $R_{ab}$ is $1/(2N^2)$. The other second derivatives of the unknown spatial metric are mixed or spatial. Introduce $\pa_\tau\gamma$ and $\pa_c\gamma$ as variables, evolving the latter by $\pa_c(\pa_\tau\gamma)$. This is a first-order system in analytic Cauchy--Kowalevski form. The spatial derivative variables remain compatible. The theorem with parameters gives an analytic solution on a common neighborhood of $(t,x)=(0,0)$.

For clarity, set $F=\Ein-\chi T$ with lower indices. By conservation $\nabla^i F_{ij}=0$, and \eqref{eq:spatial} implies $F_{ab}=\gamma_{ab}F(N_0,N_0)$ in the normal and spatial frame, now using the normal to each slice. Thus the divergence equations solve for the four normal derivatives of $F(N_0,N_0), F(N_0,\pa_a)$ in terms of these four functions and their spatial derivatives. This linear homogeneous analytic system has zero initial data. Uniqueness propagates all constraints.

The data and prescribed coefficients are even under $t\mapsto-t$. The order-two densities obey flat transport, since the density at zero vanishes. They therefore equal $\theta_\alpha^{\rm flat}\lambda_\alpha$ at that order. The metric coefficient at order two solves the same linearized analytic evolution with the same lapse, shift and initial data as $K$. Uniqueness gives the claimed expansion. The strict bounds in \eqref{eq:lift} and timelikeness persist on a smaller window.
\end{proof}

\subsection{One amplitude and the sharp order of the test}

\begin{proof}[Proof of Theorem~\ref{thm:dust}, part 1]
Repeat the mode construction of Theorem~\ref{thm:one} with the twelve-velocity set in \eqref{eq:twelve} instead of the ten-direction set. Write $f$ for the resulting analytic trigonometric profile on the patch, including displacement modes. Then
\[
             K(t,x)=t^2(k_*(x)+\eps f(x))
\]
satisfies \eqref{eq:lift} for small nonzero $\eps$. Indeed every non-displacement mode has a signed scalar stress coefficient transported by its incident velocity, and the constant background adds one to every coefficient before multiplication by $t^2$. Apply Lemma~\ref{lem:lift}.

The profile still separates polynomials. On the chosen line its jet is $p(\sigma)+\eps\Phi(\sigma\omega)$ with $p$ polynomial. Substituting into a polynomial gives a finite sum of exponentials with polynomial coefficients. Distinct frequencies give independent terms even over polynomials, as follows by applying powers of $\pa_\sigma-\ii\lambda$ to kill all frequencies except one. Thus a zero on an interval gives an identity for every torus phase at each fixed $\sigma$. The open image argument of Theorem~\ref{thm:one} applies.

If $r$ is the first possible work degree, its contribution now occurs at parameter degree $2r$. The same induction applies, with the separating pairings chosen for this new profile. The order-two balance reads $D(k_*+\eps f)=T_2$ where $T_2$ is the quadratic stress coefficient, and supplies \eqref{eq:scale} in a nonzero component. Finally, adding $\int h_{00}^{m+1}\,\dd^4x$ changes the degree-$m$ equation but contributes only from parameter order $2m$ for any such quadratic start. Thus truncation at $2m-1$ is insufficient.
\end{proof}

\subsection{Exact recovery with positive streams}

\begin{proof}[Proof of Theorem~\ref{thm:dust}, part 2]
Fix $d$ and $k=50-d$. We use different families at the same center, so no gluing of nonlinear solutions is needed. For each lower-jet unit direction $u$, repeat the local model of Section~\ref{sec:exact} with the following changes. Write $H_*=\pa^2 k_*$. The condition that $[u\ C_d(H)]$ have rank $1+d$ is a nonempty polynomial open condition in $H$. Hence it can be met arbitrarily close to $H_*$. For $d=0$ omit the spatial columns. Complete by unit columns $P_2,\ldots,P_k$ and take unisolvent nodes $(H_i,U_i)$ arbitrarily close to $(H_*,0)$ while preserving transversality.

For each node let $f_i$ be the cubic metric polynomial with three-jet $(u,H_i,U_i)$ at the origin, and let $f_b'$ be affine with lower jet $P_b$. Use the parameter-quadratic field
\begin{equation}\label{eq:quadstart}
      K_i(t)=t_1^2 f_i+t_1\sum_{b=2}^k t_b f_b'
                               +\sum_{b=2}^k t_b^2 k_* .
\end{equation}
The mixed term has zero linearized Einstein tensor. The affine stress of $f_i$ is close to $T_*$ and has zero flat divergence. The decomposition \eqref{eq:map0}--\eqref{eq:map1} yields $\lambda_\alpha\geq |t|^2/2$ after choosing a small ball and sufficiently close nodes. Lemma~\ref{lem:lift} now supplies actual solutions.

Set $t=rs$ and divide the jets by $r^2$ instead of $r$. At $r=0,s=e_1,x=0$ the lower map has value $u$ and derivative in $(s,\xi)$ equal to
\[
              [2u\ P_2\ \cdots\ P_k\ C_d(H_i)] .
\]
It is invertible. The scaled upper nodes there are $(H_i,U_i)$. The inverse argument in Section~\ref{sec:exact} reaches each common lower jet $r^2 v$ for $v$ near $u$, with unisolvent upper nodes. A uniform spacetime patch can be fixed before taking the finite cap cover. Indeed the polynomial coefficients and the chosen linear stress splittings vary in a bounded finite-dimensional set. The analytic evolution and the four density corrections are analytic in these coefficients as auxiliary parameters near the compact closure, including at nontransverse designs. They require only the fixed four independent velocity columns. A finite subcover supplies a common smaller window. The subsequent inverse argument requires transversality only for the chosen models. Choose finitely many smaller caps as before. This proves sufficiency with finitely many families, including at a single observation point when $d=0$. A nonzero quadratic reading along $e_1$ fixes the scale.

For necessity the perturbation \eqref{eq:invisible} vanishes with all derivatives along the observations. In particular it preserves both the observed equation and the scalar calibration. The dust equations depend only on the measured metric and matter fields. They remain unchanged. This lower bound concerns agreement on the stated observation set. Requiring the competing equation on a larger, unobserved region would change the data.
\end{proof}

\subsection{A single family at one fixed point}\label{sec:branches}

At a fixed point even the number of families can be reduced to one. This refinement uses a prescribed parameter dependence. The arbitrary-extension assertion of Theorem~\ref{thm:exact} concerns its original design.

\begin{theorem}[One-site realization]\label{thm:site}
For $d=0$, one analytic fifty-parameter Einstein--dust family with the twelve positive streams of Theorem~\ref{thm:dust} suffices at one fixed site. The law being identified may be smooth.
\end{theorem}
\begin{proof}
First we describe how to prescribe a metric three-jet of a solution at the origin. Consider an analytic trial field $\widehat g(t,x)$ whose expansion is
\begin{equation}\label{eq:trial}
           \widehat g=g_{\rm flat}(t,x)+|t|^2 k_*+O(|t|^3),
\end{equation}
where $g_{\rm flat}$ is a family of flat metrics equal to $\eta$ at $t=0$. Its desired contravariant stress $\widehat T^{ij}=\chi^{-1}\Ein^{ij}(\widehat g)$ and first derivatives at $x=0$ satisfy covariant conservation. On a small patch $\widehat T=|t|^2 T_*+O(|t|^3)$ including first derivatives.

Prescribe $v_\alpha=v_\alpha^0$ on the initial slice and choose the twelve $n_\alpha$ at the origin to give exactly $\widehat T(t,0)$. The matrix in \eqref{eq:dustmass} has rank ten at flat space, so an analytic right inverse corrects the leading choice $\theta_\alpha^{\rm flat}|t|^2$ by $O(|t|^3)$. Next solve for their $36$ spatial derivatives there. The velocity derivatives in time are given by \eqref{eq:dustvel} and the density derivatives in time by \eqref{eq:dustmass}. Take as independent target components the thirty spatial stress derivatives and the six $\pa_\tau T^{ab}$. Conservation determines the other four time derivatives with the metric jet fixed. At the initial point $\pa_\tau n_\alpha=-v_\alpha^a\pa_a n_\alpha$ because the spatial velocities are constant on the slice. The linear part of this affine system at flat space is exactly \eqref{eq:map1} in the independent stress coordinates, up to nonzero column scalings. It remains invertible nearby. Terms from derivatives of the metric or the velocities are $O(|t|^3)$ since those derivatives are $O(|t|)$ and the densities are $O(|t|^2)$. Thus all stress derivatives can be matched, with spatial density derivatives $O(|t|^3)$.

Use the resulting affine initial densities and solve the four constraints along the initial slice as in Lemma~\ref{lem:lift}, with lapse, shift and spatial initial data from $\widehat g$. The constraint residual and its spatial derivatives vanish at the origin by construction, so the correction preserves the prescribed values and spatial derivatives there. Throughout the smaller initial patch this correction is $O(|t|^3)$ by \eqref{eq:trial}. Positivity follows and is preserved by transport. Analytic evolution agrees with the full three-jet of $\widehat g$ at the origin. Indeed \eqref{eq:spatial} determines the second time derivatives of $\gamma$, its spatial derivatives determine the jets with two time and one spatial derivative, and its time derivative then determines the third time derivatives. All required stress data agree, and the prescribed lapse and shift fix the remaining components.

We now choose the trial family. Write $t=(z,w_1,\ldots,w_{12})\in\R^{26}\times\C^{12}$ in real coordinates. Prescribe the lower jet
\[
                  y=(z,w_1^3,\ldots,w_{12}^3)\in\R^{50}.
\]
Realize it by a flat metric $g_y$ analytic in $y$, with $g_0=\eta$. For instance pull back $\eta$ by a quadratic coordinate map fixing the origin. The derivative of the lower-jet map is onto by \eqref{eq:killing}, so a local analytic section exists after restricting to complementary coordinates.

Choose $N$ unisolvent nodes for \eqref{eq:nodes}. Since $3^{12}=531\,441>N$, assign them to distinct tuples of cube roots of unity, filling unused tuples arbitrarily. There is a real vector polynomial $P(w)$ taking those values and homogeneous of degree two in each real coordinate pair. Indeed the three roots represent three distinct real projective directions, so binary quadratics interpolate their values, and tensor products give the assertion. If $k_Z$ denotes the cubic metric polynomial with zero lower jet and upper jet $Z$, take
\[
             \widehat g=g_y+|t|^2 k_*+k_{P(w)} .
\]
The last term has parameter degree $24$, so \eqref{eq:trial} holds. The solution just constructed has exactly these jets at the site.

At a common lower jet with all complex entries nonzero, the branches differ by cube roots of unity. The flat contribution and $|t|^2 k_*$ give a common translation in the upper jets. The remaining upper nodes have a common scale $\prod |w_j|^2$ times their values at the corresponding phases. The evaluation determinant for the selected tuples on the unit circles is a trigonometric polynomial in the twelve starting angles and is nonzero at zero angles. It is therefore nonzero on a dense open set. Translation and scaling preserve unisolvence by \eqref{eq:nodes}. Every sufficiently small lower jet has all its branches inside the parameter window, and the good lower jets are dense. Continuity gives the complete work identity. Along a single real component of $w_1$ the flat correction starts at order three, so the quadratic coefficient supplies the nonzero calibration. This proves the result.
\end{proof}

\subsection{A test without third derivatives}\label{sec:balanceonly}

There is a useful distinction between detecting a symmetry of an unknown law and comparing it directly with a known candidate. In the second problem the data include the full stress in the same normalization as the measured metric. One compares two predictions for each observed two-jet.

\begin{corollary}[Pointwise balance alone]\label{cor:balanceonly}
For each $d$, the least maximal parameter dimension for distinguishing the Einstein law from all other smooth laws in \eqref{eq:variation} by pointwise balance on prescribed Einstein--dust solutions is $50-d$, under the same finite-family and compact-window conditions. No displacement work, derivatives of stress, third metric derivatives or independent calibration are needed in this comparison. At $d=0$ one analytic fifty-parameter family at a single site suffices, with at most $3^8=6561$ branches over each lower jet.
\end{corollary}
\begin{proof}
On these data $d_g T^{ij}=\chi^{-1}d_g\Ein^{ij}$. If a candidate matches the given pointwise values, its difference from the specified Einstein law vanishes there. At fixed $y$ this difference lies in $\mathcal W$ componentwise. In the construction of Theorem~\ref{thm:dust}, part 2, use nodes unisolvent for $\mathcal W$ in $H$ only and take $U_i=0$ in the initial polynomial models. At every sufficiently small nonzero $y$ the scaled Hessians remain unisolvent. Thus the two laws agree for all nearby $H$, and continuity covers $y=0$. The lower bound \eqref{eq:invisible} applies even with full pointwise balance.

For the one-site version take eight complex variables and $34$ real variables in Theorem~\ref{thm:site}. Interpolate Hessians only, using $\dim\mathcal W\leq4116<3^8$. The perturbation now has degree sixteen. The space $\mathcal W$ is also translation invariant and graded. The same determinant and positivity arguments apply. The construction uses higher derivatives internally to produce solutions, but the comparison uses only $(y,H,T)$.
\end{proof}

This direct comparison uses the observed stress to fix the scale. With just the work, every constant multiple of the Einstein density gives the same zero reading. The calibration in Theorem~\ref{thm:rigidity} is then essential. Neither comparison infers normal derivatives by differentiating data known only on a lower-dimensional set.

\section{Physical interpretation and limits}\label{sec:meaning}

\subsection{Which equation has been identified?}

The metric used in the matter action, the metric used in the work and the one varied in \eqref{eq:variation} must be the same measured field. This identification is an input. The exact conclusion in the presence of the balance equation is $\Ein^{ij}=\chi T^{ij}$. The flat reference excludes a cosmological term. The argument is local in the fields and their derivatives and gives no global existence or stability theorem.

For example, for minimally coupled real scalars use
\[
 S_{\rm m}=-\int d_g\left(\tfrac12\sum_a g^{ij}\pa_i\phi_a\pa_j\phi_a
                                      +V(\phi)\right)\dd^4x .
\]
Write the line element as $-N^2(\dd x^0)^2+\gamma_{ij}(\dd x^i+\beta^i\dd x^0)
(\dd x^j+\beta^j\dd x^0)$, now with spatial indices $i,j$. In the exact case the standard hypersurface decomposition of the identified action, modulo a boundary term, gives
\[
 N d_s\left[\frac{R(\gamma)+K:K-(\tr K)^2}{2\chi}
 +\frac12\sum_a(w_a^2-|\nabla\phi_a|_\gamma^2)-V(\phi)\right],
\]
where $d_s=\sqrt{\det\gamma}$, $K=(\dot\gamma-\Lie_\beta\gamma)/(2N)$ and
$w_a=(\dot\phi_a-\beta^i\pa_i\phi_a)/N$. Thus the momentum densities divided by $d_s$ are $p^{ij}=(K^{ij}-\gamma^{ij}\tr K)/(2\chi)$ and $y_a=w_a$. Solving for $K$ and integrating the shift term by parts gives the Hamiltonian $\int (N\HH+\beta^i\HH_i)\,\dd^3x$ with
\begin{align*}
 \HH/d_s&=2\chi\left(p:p-\tfrac12(\tr p)^2\right)-R(\gamma)/(2\chi)
    +\tfrac12\sum_a(y_a^2+|\nabla\phi_a|_\gamma^2)+V(\phi),\\
 \HH_i/d_s&=-2\gamma_{ij}\nabla_k p^{kj}+\sum_a y_a\pa_i\phi_a .
\end{align*}
Here $y_a$ denotes scalar momentum only in these formulas. Lapse and shift impose the four constraints. Work through degree three in the field perturbation fixes only the quartic truncation of the action around flat space.

\subsection{Why the order and preparation assumptions matter}

The differential order in \eqref{eq:variation} is substantive. Even at order three there is an oriented counterexample. On an oriented four-manifold let $\mathcal R$ act on two-forms by $(\mathcal R F)_{ab}=\tfrac12 R_{ab}{}^{cd}F_{cd}$ and let $*$ be the Hodge operator. The additional action
\[
                  \lambda\int d_g\,\tr_{\Lambda^2}((*\mathcal R)^3)\,\dd^4x
\]
has a nonzero third-order Euler tensor, as described in \cite[Theorem B]{NN3}. It is invariant under compact flows. Because curvature vanishes at flat space, the extra action starts at cubic order and leaves the linear calibration unchanged. It therefore passes even exact work tests. Compact flows cannot test reversal of orientation. The distinction between all local diffeomorphisms and those preserving orientation is essential in this example.

A displacement invisible in a matter experiment need not have zero geometric work. Corollary~\ref{cor:solutions} supplies that extra information only under its solution hypotheses. In the positive constructions the initial densities, geometry and coordinates are chosen together. The number twelve is optimal for the fixed-velocity linear spanning problem. We do not assert that twelve streams are necessary for every nonlinear matter model.

\subsection{What remains open}

The existence of a family on a local window leaves open the problem of preparing it by a specified apparatus or by a microscopic quantum model. We do not address caustics, evolution beyond the window or stability in a Sobolev space. Two quantitative problems remain even locally. The first is to minimize the number of distinct settings and readings at the optimal parameter dimension. A single-site family may have many parameter values giving the same lower jet. The second is to control noise amplification. In particular, the upper-jet differences in the one-site construction can be of order twenty-four in small parameters. Exact interpolation at such separations need not be numerically useful.

\paragraph{Reproducibility.}
The Python and SymPy script \texttt{RD08\_Checks\_v2.py} checks the determinants, interpolation bounds, incidence tables and ranks used for the dust data. An independent subset search verifies the fourteen-block obstruction.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{9.5pt}{11.2pt}\selectfont

\endgroup

\begin{thebibliography}{99}
\rightskip=0pt plus 1.5em
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\setlength{\itemsep}{2pt plus .4pt minus .4pt}
\bibitem{RD}
Y.~Li, \emph{Relational Dynamics and the Emergence of Physical Structure},
second, expanded edition w002, 1 January 2027,
\href{https://liyc-math.github.io/unification.html}{project page}.
Vol.~14, S10,
\href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-14.pdf\#page=1310}{\S\S563--566, P684--P687, pp.~1310--1321}
and
\href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-14.pdf\#page=1371}{\S589, P716--P717, pp.~1371--1373}.

\bibitem{Lovelock}
D.~Lovelock,
\href{https://doi.org/10.1063/1.1665613}{The Einstein tensor and its generalizations},
\emph{J. Math. Phys.} \textbf{12} (1971), 498--501.

\bibitem{NN}
A.~Navarro and J.~Navarro, Lovelock's theorem revisited,
\arx{1005.2386}.

\bibitem{AP}
I.~M.~Anderson and J.~Pohjanpelto, Variational principles for natural divergence-free tensors in metric field theories, \arx{1202.5811}.

\bibitem{BX}
D.~Bai and Y.-H.~Xing, On the uniqueness of ghost-free special gravity,
\arx{1702.05756}.

\bibitem{Wald}
R.~M.~Wald,
\href{https://doi.org/10.1103/PhysRevD.33.3613}{Spin-two fields and general covariance},
\emph{Phys. Rev. D} \textbf{33} (1986), 3613--3625.

\bibitem{BDGH}
N.~Boulanger, T.~Damour, L.~Gualtieri and M.~Henneaux, Inconsistency of interacting, multi-graviton theories, \arx{hep-th/0007220}.

\bibitem{KLOU}
Y.~Kurylev, M.~Lassas, L.~Oksanen and G.~Uhlmann, Inverse problem for Einstein--scalar field equations, \arx{1406.4776}.

\bibitem{PO}
D.~Puetzfeld and Y.~N.~Obukhov, Generalized deviation equation and determination of the curvature in General Relativity, \arx{1511.08465}.

\bibitem{KLU}
Y.~Kurylev, M.~Lassas and G.~Uhlmann, Linearization stability results and active measurements for the Einstein--scalar field equations, \arx{1405.3384}.

\bibitem{CBF}
Y.~Choquet-Bruhat and H.~Friedrich, Motion of isolated bodies, \arx{gr-qc/0605096}.

\bibitem{Grigore}
D.~R.~Grigore, Variational equations and symmetries in the Lagrangian formalism II. Arbitrary vector fields, \arx{hep-th/9512176}.

\bibitem{Torre}
C.~G.~Torre, Spinors, jets, and the Einstein equations, \arx{gr-qc/9508005}.

\bibitem{SB}
P.~Scholl, A.~Bacho, H.~Boche and G.~Kutyniok, Symbolic recovery of differential equations: the identifiability problem, \arx{2210.08342}.

\bibitem{NN3}
A.~Navarro and J.~Navarro, Lovelock's theorem at third order, \arx{2612.24992}.

\end{thebibliography}
\end{document}